\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.10in,top=.93in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Reciprocal mass of rational Lambert sums},
 pdfsubject={A quantitative necessary condition for a counterexample to Erdős problem 257}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\loc}{S_*}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\newcommand{\LL}{\mathcal L}
\begin{document}
\begin{center}
{\fontsize{16.5}{20}\selectfont\bfseries Reciprocal mass of rational Lambert sums\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}
\begin{abstract}
Let \(b\ge2\) be an integer and let \((a_d)\) be a bounded sequence of integers with
infinite support \(S\). We prove that if \(\sum_{d\ge1}a_d/(b^d-1)\) is rational, then
\[
          R(x):=\sum_{\substack{d\in S\\d\le x}}\frac1d
                  \ge c\,\frac{\log\log x}{\log\log\log x}
\]
for some \(c>0\) and all sufficiently large \(x\). This bounds the
reciprocal mass required in a counterexample to Erd\H{o}s problem~257.
If \(R(x)\) grows at most as a fixed power of \(\log\log x\),
we prove the same bound for a restricted sum. For a suitable cutoff
tending to infinity with \(x\), we require at least one prime factor
above the cutoff. The product of the prime factors up to the cutoff,
counted with multiplicity, must be \(O((\log\log\log x)^3)\).
For any infinite \(S\) with \(\liminf_{x\to\infty}R(x)\log\log\log x/\log\log x=0\),
we show that a rational linear combination of the Lambert sums over \(S\)
at powers of \(b\) is rational exactly when grouping by exponent cancels
all but finitely many terms. We also construct a set of composite
exponents with counting function asymptotic to \(x/\log x\) and
reciprocal mass \(\log\log x+O(1)\). For every infinite subset of
this set, we prove that the Lambert sums at powers of \(b\), together
with \(1\), are linearly independent over the rationals.
\end{abstract}

\section{How slowly can the reciprocal sum diverge?}\label{sec:intro}

Erd\H{o}s asked whether
\[
                 L_2(A)=\sum_{d\in A}\frac1{2^d-1}
\]
is irrational for every infinite set \(A\) of positive integers
\cite[p.~105]{E88}. This is Erd\H{o}s problem~257~\cite{Bloom}.
Convergence of \(\sum_{d\in A}1/d\) suffices for irrationality
\cite[p.~222]{E68}, \cite[Theorem~A.1]{Cook}. What if this sum diverges,
but very slowly?

For example, take
\begin{equation}\label{eq:example}
        d_n=\big\lceil n\log n\sqrt{\log\log n}\,\big\rceil,\qquad n\ge10.
\end{equation}
The series \(\sum_n 1/d_n\) diverges. Yet we prove that \emph{every}
infinite selection of the terms \(1/(2^{d_n}-1)\) has irrational sum.
One can even assign each selected term a nonzero integer weight from
any fixed finite set, allowing both signs.

For an integer \(b\ge2\) and a bounded sequence of integers \((a_d)\), put
\[
   \LL_b(a)=\sum_{d\ge1}\frac{a_d}{b^d-1},\qquad
   S=\{d\ge1:a_d\ne0\},\qquad R(x)=\sum_{\substack{d\le x\\d\in S}}\frac1d .
\]
We call \(R(x)\) the reciprocal mass of the support through \(x\).
It counts a coefficient of \(-7\) just as it counts a coefficient of \(1\).
Write \(L_b(A)=\LL_b(\ind_A)\). All logarithms are natural.

\begin{theorem}\label{thm:mass}
If \(S\) is infinite and \(\LL_b(a)\) is rational, there is a constant
\(c>0\) such that for every sufficiently large \(x\),
\begin{equation}\label{eq:main}
                  R(x)\ \ge\ c\,\frac{\log\log x}{\log\log\log x}.
\end{equation}
The constant and the threshold may depend on \(b\) and the sequence.
\end{theorem}

For irrationality it suffices that \(R(x)\log\log\log x/\log\log x\to0\)
along \emph{one} sequence \(x\to\infty\).

In~\eqref{eq:example} the \(d_n\) are strictly increasing, and the integral
of \(1/(t\log t\sqrt{\log\log t})\) is \(2\sqrt{\log\log t}\) up to a constant.
Thus the full set has mass of order \(\sqrt{\log\log x}\), by summing up
to \(n=x\) for the upper bound and \(n=\sqrt x\) for the lower bound.

One can apply the bound to the difference of two sums, even if both
sets are dense. If \(L_b(A)-L_b(B)\) is rational and the sets differ
infinitely often, the indices where they disagree must by themselves
satisfy~\eqref{eq:main}. Apply the theorem to \(\ind_A-\ind_B\).

There is also a convenient test using only counts. If \(A\) is infinite and
\[
     A(x)=\#(A\cap[1,x])=o\!\left(\frac{x}{\log x\,\log\log\log x}\right),
\]
then \(L_b(A)\) is irrational. Indeed, partial summation gives
\(A(x)/x+\int_1^x A(t)t^{-2}\,dt\) for the mass. With \(u=\log\log t\),
the comparison integral above a fixed large lower limit is
\(\int^{\log\log x}du/\log u\sim\log\log x/\log\log\log x\).

\subsection{Earlier criteria}\label{sec:earlier}

Erd\H{o}s proved the reciprocal-summability criterion for pairwise coprime
exponents and stated that one could drop coprimality \cite[p.~222]{E68}.
Cook gave a proof of the extension \cite[Theorem~A.1]{Cook}.
Our earlier work \cite[Theorem~1]{Sparse} treats signed integers under
\(\sum_d |a_d|/d<\infty\), even with unbounded coefficients. For bounded
weights Theorem~\ref{thm:mass} gives a quantitative improvement.

There are other ways to allow divergence. Cook's criteria use a weight
depending on the part of each exponent supported on finitely many primes,
a cover by divisor sums, or a union of the two
\cite[Theorems 1.2, 3.1 and 4.1]{Cook}. Ringer \cite[Theorem~9.6]{Ringer}
allows signed coefficients and Pisot bases. His hypothesis asks that,
for some \(0<\alpha\le1\), the mean of
\[
                  \biggl(\sum_{\substack{d\mid n\\d>y}}|a_d|\biggr)^\alpha
\]
over \(1\le n\le N\) tend to zero as \(y\to\infty\), uniformly in \(N\).
Section~\ref{sec:examples} gives a comparison with both criteria.

Theorem~\ref{thm:mass} asks only how fast the reciprocal sum grows.
It gives no obstruction for the set of all primes, whose mass is
\(\log\log x+O(1)\). Tao and Ter\"av\"ainen \cite[Theorem~1.3]{TT}
proved irrationality for that set at base two. Our prime results
\cite[Theorem~1]{Prime} give linear independence at the powers of
a base for every infinite set of primes. Section~\ref{sec:powers}
gives the corresponding result under a growth condition, allowing
composite exponents, and describes exactly when relations occur if
only finitely many primes appear as factors.

\subsection{Where must the mass occur?}\label{sec:where}

The primes provide a useful comparison. A counterexample must have at
least their reciprocal mass up to a factor of order \(\log\log\log x\).
Can we say more if the mass is as large as that of the primes, but
the exponents are composite?

To see where the denominator in~\eqref{eq:main} comes from, expand
\(1/(b^d-1)=b^{-d}+b^{-2d}+\cdots\). The coefficient at position \(n\)
now receives a contribution from each \(d\in S\) dividing \(n\).
We compare two blocks of \(J\) consecutive positions. The terms beyond
a block carry a factor \(b^{-J}\), so \(J\) of order \(\log T\) suffices
to suppress a tail of size \(T=\log\log x\). But each unwanted divisor
has \(J\) chances to appear. This costs a factor \(J\) in our estimates
and leads to the lower bound \(T/J\).

We can restrict which divisors occur. From each \(d\le x\) remove
the prime factors up to \(Z\), with multiplicity. We keep \(d\)
if their product is small and something remains, giving the set
\[
 \mathcal G(J,Z)=\{h v: 1\le h\le J^3,\ v>1,\
                           \text{every prime dividing }v\text{ exceeds }Z\}.
\]
Here \(h,v\) are integers and \(Z>J^3\), so \(h\) is exactly the part
stripped off. Every prime exceeding \(Z\) passes with \(h=1\).
We write \(U\gg V\), or \(V\ll U\), for \(U\ge cV\) with \(c>0\).
Subscripts indicate allowed dependence of the constant.

\begin{theorem}\label{thm:loc}
Under the hypotheses of Theorem~\ref{thm:mass}, put \(T=\log\log x\).
For all sufficiently large \(x\) and every integer \(J\) satisfying
\begin{equation}\label{eq:range}
       10\log T\le J\le 10^{-6}T,\qquad R(x)\le \exp(J/5),
\end{equation}
we have
\begin{equation}\label{eq:localized}
   \sum_{\substack{d\in S\cap\mathcal G(J,Z)\\d\le x}}\frac1d
                \gg_{a,b} \frac TJ,\qquad
         Z=T^{\exp(T/(10^4 J))}.
\end{equation}
\end{theorem}

In particular, if \(R(x)\) grows at most polynomially in \(T\), the
lower bound in Theorem~\ref{thm:mass} must already hold on this
restricted set of exponents. Indeed, if \(R(x)\le T^k\) for fixed
\(k>0\), take \(J=\lceil(10+5k)\log T\rceil\). Then a mass of at
least \(c_{a,b,k}T/\log T\) must come from exponents of the form
\[
      h v,\quad h\ll_k(\log T)^3,\quad v>1,\quad
             p\mid v\ \Longrightarrow\
             p>\exp\!\big(\exp(c_k T/\log T)\big)
\]
for some \(c_k>0\), where \(p\) denotes a prime. We impose no bound
on the number of prime factors of \(v\).

\begin{proof}[Deduction of Theorem~\ref{thm:mass}]
If \(R(x)>T\), the bound holds already. At every other sufficiently
large \(x\), take \(J=\lceil10\log T\rceil\) in Theorem~\ref{thm:loc}
and count all of \(S\) instead of just the indicated part.
\end{proof}

\section{Examples and linear independence}

\subsection{A set of composite exponents as dense as the primes}\label{sec:examples}

Select \(d\ge e^3\) whenever \(\lfloor\log d\rfloor\) divides \(d\). Thus
\[
       A_0=\bigcup_{k\ge3}\{d\in\N:e^k\le d<e^{k+1},\ k\mid d\}.
\]
The first block consists of \(21,24,\ldots,54\), the next of
\(56,60,\ldots,148\). The set has about as many members through \(x\)
as there are primes, and its reciprocal mass agrees with theirs up to
a bounded error. Yet \emph{every infinite subset} gives an irrational
Lambert sum, even with arbitrary bounded nonzero integer weights.

Indeed, a segment of length \(L\) in block \(k\) contains \(L/k+O(1)\)
members. Below \(x\exp(-\sqrt{\log x})\) even the count of all integers
is \(o(x/\log x)\). Above that point and up to \(x\) we have
\(k\sim\log x\) uniformly, with total rounding error \(O(\log x)\).
Hence \(A_0(x)\sim x/\log x\). Consecutive members differ by \(k\)
within a block and by at most \(2k+1\) across its upper boundary.
Each complete block contributes
\[
      \frac1k\sum_{e^k/k\le m<e^{k+1}/k}\frac1m=\frac1k+O(e^{-k}).
\]
There is at most one partial block, so the mass through \(x\) is
\(T+O(1)\), where \(T=\log\log x\). Theorem~\ref{thm:mass} alone
allows this much mass.

Theorem~\ref{thm:loc} asks where the mass occurs. Take
\(J=\lceil10\log T\rceil\). Every subset satisfies~\eqref{eq:range}
for large \(x\), since \(e^{J/5}\ge T^2\). Now
\[
      \log\log Z=\log\log T+\frac{T}{10^4J}>\log T
                              =\log\log(\log x)
\]
eventually. Thus \(k\le\log x<Z\) for every block we encounter.
Stripping off the small prime factors of any member removes at least
the whole factor \(k\). Only blocks with \(k\le J^3\) can contribute
to~\eqref{eq:localized}. Their combined mass is \(O(\log J)=o(T/J)\),
which proves the assertion.

\paragraph{Adding primes and their doubles.}
We can make Cook's and Ringer's criteria in Section~\ref{sec:earlier} fail
while preserving the counting asymptotic and the conclusion for
every infinite subset. We need a set \(\mathcal P\) of primes with
divergent reciprocal sum that contributes very little to~\eqref{eq:localized}.

Put \(N_i=\exp(\exp i)\). In each interval \([N_i,N_{i+1})\), \(i\ge2\),
list the primes in increasing order and take those of ranks \(i,2i,3i,\ldots\)
for \(\mathcal P\). By Mertens' formula \cite[p.~52, (13)]{Mertens}
the sum of all prime reciprocals in the interval is \(1+o(1)\).
The selected primes contribute \((1+o(1))/i\). Indeed, the sums for
any two residue classes of ranks modulo \(i\) differ by at most
\(1/N_i\), since their terms interlace in decreasing order.
Thus \(\sum_{p\in\mathcal P}1/p\) diverges. Only intervals with
\(i\le T\) meet \([1,x]\), so adding \(\mathcal P\) and \(2\mathcal P\)
to \(A_0\) costs only \(O(\log T)=o(T/J)\) in mass through \(x\).
The same proof of irrationality applies.

Of the \(\pi(x)\) primes through \(x\), at most \(\pi(x)/i_0\) are
selected from intervals with \(i\ge i_0\). Earlier intervals contain
only finitely many primes for fixed \(i_0\). Letting \(x\) and then
\(i_0\) tend to infinity gives \(\mathcal P(x)=o(\pi(x))\). By the prime
number theorem the enlarged set still has counting function
asymptotic to \(x/\log x\).
Our earlier paper \cite[Section~1.2]{Three} uses a related construction
with products of three primes. Here even the number of distinct prime
factors is unbounded, since we may take \(k\) to be a product of
arbitrarily many distinct primes. The new members can only shorten the
gaps in \(A_0\), so the consecutive gaps are still \(O(\log x)\) through \(x\).

\paragraph{Comparison with Cook and Ringer.}
Both criteria fail even for \(A_0\cup2\mathcal P\), which contains
only composite numbers. For \(p\) outside Cook's fixed list of primes the base-two
weight of \(2p\) is \(1/(3p)\) if the list includes 2 and \(1/(2p)\)
otherwise \cite[Theorem~1.2]{Cook}. Thus the weighted condition can
absorb only those doubles for which the corresponding primes have
finite reciprocal sum.

The same is true of the divisor cover. Such a cover would bound the
mean of \(\log\max(1,f)\) over a full period uniformly for the divisor
count \(f\) of any finite subset of the covered set
\cite[Section~5.1, (7)]{Cook}. For a finite list of doubles \(2p\),
average over twice the product of the primes. On the even integers
the divisibility indicators are independent, with probabilities \(1/p\).
Their sum \(f\) has conditional mean \(m=\sum 1/p\) and variance
at most \(m\). As \(m\) grows, \(f\ge m/2\) on a proportion tending
to one of the even integers. This contradicts the uniform bound.
Hence even the union of the two parts cannot cover \(2\mathcal P\).

Choosing the doubles above any cutoff \(y\) also makes the mean of
\(f^\alpha\) arbitrarily large for every \(\alpha>0\). This rules out
Ringer's hypothesis \cite[(9.2)]{Ringer}. Both obstructions persist
when we include \(\mathcal P\) itself.

\subsection{All powers of one base}\label{sec:powers}

The sums at bases \(b\) and \(b^2\) can share terms, since doubling
an exponent has the same effect as squaring the base. For example,
for \(A=\{1,2,4,8,\ldots\}\) we have \(L_b(A)-L_{b^2}(A)=1/(b-1)\).
The next result detects all such relations in our range. The
example of Section~\ref{sec:examples} has a further property.
Even if we select only powers of two from it, no such relation
survives for an infinite selection.

\newpage
\begin{corollary}\label{cor:powers}
Let \(A\) be infinite and suppose
\[
        \liminf_{x\to\infty}\frac{\log\log\log x}{\log\log x}
                \sum_{\substack{d\le x\\d\in A}}\frac1d=0 .
\]
For every finitely supported rational sequence \((c_j)_{j\ge1}\),
\begin{equation}\label{eq:dilation}
     \sum_j c_j L_{b^j}(A)\in\Q
       \quad\Longleftrightarrow\quad
     \sum_{j\mid n}c_j\ind_A(n/j)=0
                      \quad\text{for all sufficiently large } n .
\end{equation}
If infinitely many primes divide members of \(A\), then
\(1,L_b(A),L_{b^2}(A),\ldots\) are linearly independent over \(\Q\).

For every infinite \(A\subseteq A_0\cup\mathcal P\cup2\mathcal P\)
from Section~\ref{sec:examples}, \eqref{eq:dilation} holds and
\(1,L_b(A),L_{b^2}(A),\ldots\) are linearly independent over \(\Q\),
even if only finitely many primes divide members of \(A\).
\end{corollary}

\begin{proof}
Clear denominators in the \(c_j\). Grouping the terms by their exponent
at base \(b\) gives the bounded integer coefficients \(a_n\) on the
right of~\eqref{eq:dilation}. Their support lies in the union of \(jA\)
over the finitely many \(j\) with \(c_j\ne0\). Its mass through \(x\)
is at most that of \(A\) times \(\sum_{j:c_j\ne0}1/j\).
Theorem~\ref{thm:mass} gives the forward implication, and a finite sum
is rational.

For the enlarged set, apply the proof in
Section~\ref{sec:examples} to this finite union of dilates. If
\(d\) belongs to block \(k\) and \(jd\le x\), then \(k\mid jd\)
and \(k\le\log x<Z\). Again only \(k\le J^3\) can contribute.
Dilation by \(j\) multiplies each reciprocal by \(1/j\), so the
combined mass in~\eqref{eq:localized} is still \(O(\log J+\log T)\)
for any fixed finite list of dilates, including the added primes and
doubles. The total mass is \(O(T)\), so Theorem~\ref{thm:loc}
again gives the forward implication.

Now suppose \((c_j)\ne0\) and \((a_n)\) has finite support.
Let \(P\) contain all primes dividing the indices of nonzero terms
of either sequence, with \(P\) finite. Let \(j_0\) be the least index
with \(c_{j_0}\ne0\). If any member of \(A\) has a prime factor outside
\(P\), take the least such \(d\). Then \(a_{j_0d}=0\).
But each larger \(j\) with \(c_j\ne0\) dividing \(j_0d\) leaves a quotient
smaller than \(d\) that still has a prime factor outside \(P\).
Hence \(a_{j_0d}=c_{j_0}\), a contradiction. This proves the assertion
for sets involving infinitely many primes.

For the enlarged example, suppose now that all prime factors of members
of \(A\) lie in \(P\). Then only finitely many added primes or doubles
can belong to \(A\). Every remaining member \(d\) lies in a block whose index
\(k\) also has all its prime factors in \(P\), since \(k\mid d\).
Thus \(A\) must skip arbitrarily long runs of blocks.

Indeed, choose a positive integer \(L\) with \(e^L>j/j_0\) whenever
\(c_j\ne0\). Choose distinct primes \(q_0,\ldots,q_{L-1}\) outside \(P\).
By the Chinese remainder theorem there are arbitrarily large \(K\)
with \(q_i\mid K+i\) for \(0\le i<L\), so none of these \(L\) indices
can occur. For such \(K\) sufficiently
large, \(A\) misses \([e^K,e^{K+L})\). Take its first member \(d\)
after this gap. For every \(j>j_0\) with \(c_j\ne0\),
\[
                       e^K<j_0d/j<d .
\]
Thus \(j_0d/j\notin A\). Again \(a_{j_0d}=c_{j_0}\ne0\), now for
arbitrarily large \(d\), contradicting finite support.
\end{proof}

For instance, \(A_0\) contains \(64\) and \(128\) in block 4, then
no further power of two until \(4096\) in block 8. Each block with
\(k=2^r\), \(r\ge2\), contains a power of two since the ratio of its
endpoints is \(e>2\). That power exceeds \(k\), so it is divisible by
\(k\). Thus we have infinitely many powers of two, but with gaps
that prevent the cancellation we saw for the set of \emph{all} powers of two.

For the opening sequence~\eqref{eq:example}, independence follows from
the first part of the corollary. Its divergent reciprocal sum forces
infinitely many distinct prime factors, since the reciprocals of products
of a fixed finite list of primes sum to a finite product of geometric series.

\smallskip
More generally, suppose~\eqref{eq:dilation} holds and only primes
in a finite set \(P\) occur in \(A\). Write \(v_p(d)\) for
the exponent of \(p\) in \(d\). Then the family including \(1\) is
dependent precisely when the following series is a rational function over \(\Q\).
\[
                      G=\sum_{d\in A}\prod_{p\in P}X_p^{v_p(d)}.
\]
Indeed, put \(u(j)=j/\prod_{p\in P}p^{v_p(j)}\), so that
\(j=u(j)\prod_{p\in P}p^{v_p(j)}\). Multiplication by \(d\in A\)
preserves \(u(j)\) and adds the corresponding exponents.
Thus for each fixed \(u\), the coefficients in~\eqref{eq:dilation}
with \(u(n)=u\) are the coefficients of
\(G\cdot\sum_{u(j)=u}c_j\prod_{p\in P}X_p^{v_p(j)}\).
At least one multiplier is nonzero in a dependence, and its
product with \(G\) is a polynomial. Conversely, a nonzero polynomial
clearing the denominator of \(G\) supplies the \(c_j\) with coprime
part one. This finite-prime case already follows from \cite[Theorem~1]{Sparse}.

\section{Two readings of the same sum}\label{sec:plan}

We turn to the proof of Theorem~\ref{thm:loc}. We first explain the
integer comparison we want to make. We then construct two residue
classes and show why controlling the small primes alone leaves a
question about the reciprocal mass.

\subsection{The integer test}

Write \(C=\sup_d |a_d|\) and \(F(k)=\sum_{d\mid k}a_d\).
Expanding the geometric series and using absolute convergence gives
\[
                \LL_b(a)=\sum_{k\ge1}b^{-k}F(k).
\]
Erd\H{o}s used this expansion and congruences on consecutive arguments
of the divisor function for the full series \cite[pp.~63--64]{E48}.
He used the restricted divisor count for a pairwise coprime set in
\cite[p.~223, (3)]{E68}.
For a sparse support, one can average over a progression to control
the contribution of large divisors, as in \cite[Appendix~A]{Cook}
and \cite[Section~2]{Sparse}.

Suppose \(\LL_b(a)\) is rational with \(S\) infinite. Fix \(m\ge1\)
with \(b^m>C\). There is an integer \(q\ge1\) coprime to \(b\)
such that, for all sufficiently large \(n\),
\begin{equation}\label{eq:test}
      U(n)=q\sum_{j\ge1}b^{-j}F(n+s_j)\in\Z,\qquad s_j=j-m .
\end{equation}
Indeed, remove from the reduced denominator all prime factors of \(b\)
to obtain \(q\). Multiplication by \(b^{n-m}\) clears the removed part,
and the terms with \(k\le n-m\) now contribute integers.

We want two readings of~\eqref{eq:test} that agree near the beginning,
except for a change of one coefficient at the central position \(j=m\).
The change \(qa_t/b^m\) has distance at least \(b^{-m}\) from the integers
whenever \(a_t\ne0\). Thus if we can keep the remaining differences
small, the two readings cannot both be integers.

\subsection{How to change just one coefficient}

For example, suppose 36 is the first member of \(S\) divisible by 9.
Then
\[
              F(36)-F(12)=a_9+a_{18}+a_{36}=a_{36}.
\]
To pass from 36 to 12 we need only change the exponent of 3.
Change the central residue from \(0\) to \(3\) modulo 9 while keeping
all the other prime coordinates fixed. At distances 1 and 2 from the
centre neither choice gives a multiple of 3. With a large prime power
in place of 9, this leaves a long interval undisturbed.

We use Ringer's change of one prime power
\cite[Appendix~F.11.1, pp.~134--135]{Ringer}. See also Cook's
differences of divisor counts \cite[Lemma~6.57]{Companion}.
Ringer obtains integrality at prescribed residues under a vanishing
moment hypothesis. Here the large divisors may have substantial mean.
We choose a record to isolate a single coefficient and will construct
ordinary integers realizing the comparison to within a small error.

Read \(S\) in increasing order. Take a member \(t\) whose largest
prime power \(P=p^\alpha\) exceeds every prime power dividing any
earlier member. Such records are unbounded, since the integers with
all prime powers at most \(P\) divide \(\operatorname{lcm}(1,\ldots,P)\).
In particular,
\begin{equation}\label{eq:record}
             F(t)-F(t/p)=a_t,\qquad \log t=O(P).
\end{equation}
Indeed, the proper divisors of \(t\) containing \(P\) are absent from
\(S\). For the second estimate, the elementary Chebyshev bound
\(\sum_{\ell\le y,\ \ell\ {\rm prime}}\log\ell\le 2y\)
\cite[Theorem~11]{Villarino} gives the stated bound on the logarithm
of the least common multiple by summing over powers.

Set \(A=p^{\alpha-1}\lfloor p/2\rfloor\), so \(P/3\le A\le P/2\).
At \(p\) we will choose a residue \(z\equiv A\pmod P\) to higher
precision. At all other small primes we keep the residue of \(t\).
The two lists of intended small factors are
\[
         d_j=t+s_j,\qquad
         d'_j=\frac{t+s_j}{p^{v_p(t+s_j)}}\,p^{v_p(z+s_j)}.
\]
Choose \(P>3m\). At the centre the two entries are \(t\) and \(t/p\).
For \(0<|s_j|<P/3\) the entries agree. Indeed, the two arguments
at \(p\) agree modulo \(p^{\alpha-1}\) and neither is divisible by \(P\).

For now let \(H\ge J\ge m\) be integers. We use a positive representative
for \(z\) and require
\begin{equation}\label{eq:good}
          p^{v_p(z+s)}\le P(s+1)^{3/2}
                  \qquad (P/3\le s\le H).
\end{equation}
Section~\ref{sec:scale} will show that most lifts satisfy~\eqref{eq:good}.
We use the bound twice.
First, \(d_j,d'_j\ll_t(j+1)^{5/2}\) for \(1\le j\le H\).
Second, we can fix the record \(t\) so large that for every such choice
\begin{equation}\label{eq:separation}
    \dist\biggl(q\sum_{j=1}^J b^{-j}\big(F(d_j)-F(d'_j)\big),\Z\biggr)
                                      \ge \tfrac12 b^{-m}.
\end{equation}
To see this, consider the terms with \(s_j\ge P/3\). Up to \(P^2\)
both entries have logarithm \(O(P)\) by~\eqref{eq:record} and~\eqref{eq:good}.
Their divisor counts are \(\exp(o(P))\), by
\(\tau(u)\ll_\eps u^\eps\) for every \(\eps>0\).
This elementary bound follows by bounding \(v+1\) by \(\ell^{\eps v}\)
for all sufficiently large primes \(\ell\), and allowing a fixed factor
at each smaller prime. Since \(|F|\le C\tau\), the geometric weights
make this contribution \(o(1)\) as \(P\to\infty\).
For \(s>P^2\) even the size bound \(P(t+s)(s+1)^{3/2}\) is enough.
The central term now gives~\eqref{eq:separation}. From here on \(t,p,P\)
are fixed. Constants in estimates may depend on these data, \(b\) and \(a\).

\subsection{What the sieve must do}\label{sec:strategy}

A number \(n\) in a prescribed residue class can have \(n+s_j\)
divisible by many more members of \(S\) than the intended \(d_j\).
We will exclude primes in an intermediate range at all of the first
\(J\) positions. Each extra divisor must then consist of a factor of
\(d_j\) times a nonempty product of very large primes. These are exactly
the kinds of exponents counted in~\eqref{eq:localized}.

We can also forbid these extra divisors up to a cutoff \(Y\).
The difficulty comes when we test for one further divisor \(d>Y\).
For instance, in a sample of size about \(M\), a divisibility condition
with \(d\) near \(M^{9/10}\) leaves only about \(M^{1/10}\) choices.
To use the same counting argument on that shorter sample, we will
keep the exclusions up to \(Y^{1/10}\). How much more likely does
survival become when the exclusions between \(Y^{1/10}\) and \(Y\)
are dropped?

We choose \(M\) and \(Y\) together so that two effects balance.
Near \(Y\), little mass is released when the cutoff is lowered.
Near \(M\), where the sample shrinks most severely, there is very
little mass to test. This balance allows us to estimate the remaining
divisors \emph{among the survivors}, even when survival is rare.

\section{Choosing the progressions and the scale}\label{sec:scale}

Suppose Theorem~\ref{thm:loc} fails. Along a sequence \(x\to\infty\)
choose \(J\) satisfying~\eqref{eq:range} with
\[
        \loc=S\cap\mathcal G(J,Z)\cap[1,x],\qquad
        R_*=\sum_{d\in\loc}1/d=o(T/J).
\]
All limits below are along this sequence. The first \(J\) positions
will be sieved. Beyond \(H=\lceil T^2\rceil\) the geometric decay
will suffice even if we charge the full cost of the sieve.
Use the prime cutoff \(D=10^{-4}T\), so \(J\le D/100\) and
\(Z>T^6\). For each prime \(\ell\le D\) take the least power
\(\ell^{k_\ell}>(H+t+100)^6\), and let
\[
                        W=\prod_{\ell\le D}\ell^{k_\ell}.
\]
For large \(T\), \(\log W\le .01T\). Indeed, the Chebyshev bound above
gives \(\pi(D)\le 5D/\log D\) by separating primes below \(\sqrt D\),
and the logarithm of each power is at most \(6\log(H+t+100)+\log D\).
All products and sums indexed by \(\ell\) below run over primes.

\subsection{Choosing the higher digits at the marked prime}

The residue modulo \(P\) already produces the change we need at
the centre. We can still choose the higher digits to limit the number
of unwanted divisors at the other positions.

Use the progression \(n\equiv t\bmod W\) and a second progression
obtained by changing only the component modulo \(p^{k_p}\) to \(z\).
Choose \(z\) uniformly among the lifts of \(A\bmod P\) modulo
\(p^{k_p}\). Failure of~\eqref{eq:good} at \(s\) has probability
at most \((s+1)^{-3/2}\). Indeed the first power above the bound
in~\eqref{eq:good} is at most \(p^{k_p}\), and requiring divisibility
by that power specifies the further digits. The sum of these probabilities
is \(O(P^{-1/2})<1/4\) by our choice of a sufficiently large record.

On either progression put \(g_j=(n+s_j,W)\) for \(j\le H\), using
parentheses for the greatest common divisor. With a good lift, the full
part of \(n+s_j\) supported on primes at most \(D\) is \(g_j\).
Indeed all prescribed valuations are strictly below \(k_\ell\).
At primes other than \(p\) this follows from \(t+s_j\le t+H\),
and at \(p\) from the bounds in Section~\ref{sec:plan}. In particular
\begin{equation}\label{eq:growth}
         g_j\ll_t (j+1)^{5/2}\quad(j\le H),\qquad
         g_j=d_j\ \text{or}\ d'_j,\quad g_j\le J^3\quad(j\le J).
\end{equation}
Indeed, for large \(T\) we have \(t+J<D\) and \(p\le D\), so every
prime factor of the first \(J\) entries is at most \(D\). The choice
of list is fixed by the progression. The size bound follows since
\(J\to\infty\) with \(t\) fixed.

There is a second reason to choose the lift carefully. Once we exclude
the intermediate primes, a divisor \(d=hv\in\loc\) can occur at
position \(j\) only if \(h\mid g_j\). For each such \(j\) the remaining
test \(v\mid n+s_j\) has probability \(1/v=h/d\) in uniform residues.
Compared with \(1/d\), we lose a factor \(h\) but expect only about
\(J/h\) eligible positions. The difficulty is the rounding error.
When \(h>J\), even one eligible position costs more than \(J/d\).

To control this error, put
\[
                       B_d=h\,\#\{j\le J:h\mid g_j\}.
\]
We claim \(\E B_d\ll_t J\) on each progression, averaging over the
higher digits. We use the definition of \(g_j\) by gcd even for bad lifts.

For the first progression any contributing \(h\) is at most \(t+J\)
and occurs at most \(1+J/h\) times. For the second, write
\(h=p^\beta h_0\) with \(p\nmid h_0\). If \(h_0>t+J\) there are
no candidates. Otherwise there are at most \(1+J/h_0\), each requiring
\(p^\beta\mid z+s_j\) with probability at most \(P/p^\beta\). Thus
\(\E B_d\le P(h_0+J)\ll_t J\) in this case.
Averaging the sum of the two costs, we can fix a good lift for which
\begin{equation}\label{eq:lift}
          \sum_{d\in\loc}\frac{B_d}{d}\ll_t J R_*
                            \qquad\text{on both progressions}.
\end{equation}
Indeed, the sum of the two costs exceeds four times its mean with
probability at most \(1/4\), and bad lifts have probability below \(1/4\).
The lift may depend on \(x,J\).

\subsection{Two endpoints on the double logarithmic scale}

Write \(R_0=R(x)\), and put
\[
             r=\frac{R_*+T^{-1}}{T},\qquad
             r_0=\frac{R_0+1}{T}.
\]
The added terms keep both quantities positive. We have \(Jr=o(1)\).
For \(0<y<z\le x\), let
\(\mu(y,z)=\sum_{d\in\loc,\ y<d\le z}1/d\), and define
\(\mu_0(y,z)\) with \(S\) in place of \(\loc\).

On the \(\log\log\) scale we have an interval of length \(T/2\) in
which to choose the upper endpoint \(u=\log\log M\). The sieve cutoff
\(Y=M^{1/T^5}\) moves with it, always \(5\log T\) units to its left.
At \(u\) we control the mass with weights \(1/d\). At \(u-5\log T\)
we control the mass with weights \(B_d/d\). In each case we want the
mass per unit length immediately to the left of the endpoint to be at
most a constant times its average over the whole scale. This must hold for
every interval width at once, since the divisor tested later determines
that width.

\begin{lemma}\label{lem:scale}
There is \(u\in[T/2,T]\) such that, on putting
\[
                 M=\exp(\exp u),\qquad Y=M^{1/T^5},
\]
we have, for both progressions,
\begin{align}
 \mu(Y,M)&\ll r\log T, \label{eq:massMY}\\
 \mu(M^{1-e^{-s}},M)&\ll r e^{-s},\quad
 \mu_0(M^{1-e^{-s}},M)\ll r_0 e^{-s}
                                  &&(s\ge1/2),\label{eq:massM}\\
 \sum_{\substack{d\in\loc\\Y^{e^{-s}}<d\le Y}}\frac{B_d}{d}
                          &\ll J r s &&(s>0).\label{eq:massY}
\end{align}
\end{lemma}

\begin{proof}
For a finite positive measure of mass \(L\) on the line, the set of
endpoints \(w\) for which some interval \([w-h,w]\), \(h>0\), has
mass greater than \(\lambda h\) has length at most \(3L/\lambda\).
Enlarge each offending interval slightly to an open one retaining the
strict inequality. For a finite subcover of any compact part of their
union, select disjoint intervals greedily in decreasing order of length.
Their concentric triples cover that part, giving the bound.

Put the weights \(1/d\) for \(d\ge2\) at \(\log\log d\), first for
\(\loc\) and then for \(S\cap[1,x]\). Use the bound at \(w=u\) with
\(\lambda=100r,100r_0\), respectively. For the two lists of weights
\(B_d/d\), use it at \(w=u-5\log T=\log\log Y\), with
\(\lambda=C_t Jr\) for a sufficiently large constant by~\eqref{eq:lift}.
Translation preserves length. Each of the four excluded sets has length
at most \(3T/100\), so some \(u\) works for all four.
The relevant interval lengths are \(5\log T\),
\(-\log(1-e^{-s})\le2e^{-s}\) for \(s\ge1/2\), and \(s\), respectively.
\end{proof}

We now take \(n\in(M/3,2M/3]\) on each progression. All \(n+s_j\)
through \(H\) lie between 1 and \(M\). We will lower the cutoff \(Y\)
as far as \(Y^{e^{-T/4}}\). Even this cutoff exceeds \(Z\), since
its double logarithm is \(u-5\log T-T/4\), whereas
\(\log\log Z=\log\log T+T/(10^4J)=o(T)\).

\section{The cost of avoiding divisors}\label{sec:model}

Call a divisor \emph{supported} if it belongs to \(S\). At each of the
first \(J\) positions we want to retain the supported divisors of
\(g_j\) while excluding all others up to a cutoff \(y\).
We work on one progression at a time. For \(Y^{e^{-T/4}}\le y\le Y\)
let \(E(y)\) be the event that the following conditions hold at every
\(j\le J\).
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt,topsep=4pt]
\item No prime in \((D,Z]\) divides \(n+s_j\).
\item No \(d\in\loc\) with \(d\le y\) divides \(n+s_j\).
\end{enumerate}
After (i), the part of \(n+s_j\) supported on primes through \(Z\)
is exactly \(g_j\). Thus under \(E(Y)\) the supported divisors up to
\(Y\) at position \(j\) are exactly the supported divisors of \(g_j\).
This is where the restriction to \(\mathcal G(J,Z)\) enters. A divisor
using any larger prime has small part dividing \(g_j\le J^3\).

To estimate the cost of (ii) we will add the forbidden divisors one
at a time. First calculate with independent uniform residues of \(n\) at primes
\(\ell>D\), to the highest power needed at each prime. This is a finite
model, with residues at \(\ell\le D\) already fixed by the progression.
Write \(V(y)\) for the probability of \(E(y)\) in this model.
Write \(\mathcal A_j(d)\) for the event
\(d\mid n+s_j\). We say that \(\ell\) \emph{hits} a position \(j\) if \(\ell\mid n+s_j\).
Unless otherwise stated we count hits only among
the \(J\) early arguments. Since \(\ell>D>J\), the \(J\) roots are
distinct modulo \(\ell\). Thus the probability of no hit is \(1-J/\ell\).

\subsection{Deleting the primes of one divisor}\label{sec:delete}

Avoiding one divisor can make another more likely. For example, if a
prime misses the first of two consecutive integers, its probability of
dividing the second increases from \(1/\ell\) to \(1/(\ell-1)\).
The next observation controls this effect no matter how many divisors
we have already excluded.

\begin{lemma}\label{lem:delete}
Let \(E\) consist of any of the exclusions above, and let \(U\) be
a finite set of primes above \(D\). In all the divisibility tests for
\(E\), set the valuations at primes in \(U\) to zero. Denote the relaxed
event by \(E^{-U}\). In the residue model,
\begin{equation}\label{eq:remove}
        \Pr(E^{-U})\prod_{\ell\in U}(1-J/\ell)
                                \ \le\ \Pr(E)\ \le\ \Pr(E^{-U}).
\end{equation}
Consequently, for a positive integer \(v\) with all prime factors in \(U\),
\[
        \Pr\big(\mathcal A_j(v)\mid E\big)
                       \le \frac1v\prod_{\ell\in U}(1-J/\ell)^{-1}.
\]
\end{lemma}

\begin{proof}
Deleting hits can only help avoidance. When all the primes of \(U\)
miss every early argument, the two tests agree. This last event is
independent of \(E^{-U}\), proving~\eqref{eq:remove}.
Also \(E^{-U}\) is independent of the event \(v\mid n+s_j\), which has
probability \(1/v\). Intersect with \(E^{-U}\) in place of \(E\) in
the numerator of the conditional probability, and use the lower bound
in~\eqref{eq:remove} for the denominator.
\end{proof}

For \(d\ge1\) write
\[
          Q(d)=\prod_{\substack{\ell\mid d\\\ell>D}}(1-J/\ell)^{-1},
          \qquad \omega(d)=\#\{\ell:\ell\mid d\}.
\]
For positions after the first \(J\) we can afford a modest loss, since
the weights are then exponentially small in \(J\). In the first \(J\)
positions the intermediate prime exclusions give a much better bound.
For \(\omega(d)\le T\log T\),
\begin{equation}\label{eq:price}
  Q(d)\le e^{J/5},\qquad
  Q(d)=1+o(1)\quad\text{if no prime in }(D,Z]\text{ divides }d .
\end{equation}
Indeed, \(\log Q(d)\le 2J\sum_{\ell\mid d,\ \ell>D}1/\ell\).
The sum is at most
\[
       \sum_{D<\ell\le T(\log T)^2}\frac1\ell+\frac{1}{\log T}=o(1)
\]
by Mertens' formula. In the second case it is at most \(T\log T/Z\).
The remaining integers cost very little in aggregate. Since
\(Q(d)\le(3/2)^{\omega(d)}\), for some absolute \(c_1>0\),
\begin{equation}\label{eq:many}
  \sum_{\substack{d\le M\\\omega(d)>T\log T}}\frac{Q(d)}d
  \le (3/4)^{T\log T}\sum_{d\le M}\frac{\tau(d)}d
  \le (3/4)^{T\log T}(1+\log M)^2
  \le e^{-c_1 T\log T}.
\end{equation}
Here \(2^{\omega(d)}\le\tau(d)\), and summing over factor pairs
gives the second inequality.

\subsection{Lowering the cutoff}

\begin{lemma}\label{lem:model}
Uniformly in \(0\le s\le T/4\), the model satisfies
\begin{equation}\label{eq:ratios}
 V(Y)\ge e^{-.002T},\qquad
 \frac{V(Y^{e^{-s}})}{V(Y)}
                  \le \exp\!\big(O(Jrs)+o(1)\big).
\end{equation}
\end{lemma}

\begin{proof}
The first exclusions have probability \(\prod_{D<\ell\le Z}(1-J/\ell)\).
Its negative logarithm is at most
\[
  2J\big(\log\log Z-\log\log D+o(1)\big)
      = 2J\big(T/(10^4J)+o(1)\big)\le .001T .
\]
This factor is common to both cutoffs.

Now impose the second exclusions, one pair \((d,j)\) at a time.
A \(d=h v\in\loc\) with \(h\nmid g_j\) cannot divide \(n+s_j\)
after the first exclusions. Otherwise the condition to exclude is
\(v\mid n+s_j\). Whatever earlier exclusions have been imposed,
Lemma~\ref{lem:delete} bounds its probability by \(Q(v)/v\).
This is less than \(1/2\), since every factor
\((\ell^{v_\ell(v)}(1-J/\ell))^{-1}\) is at most \(1/(Z-J)\)
and \(v>1\).

Thus each exclusion costs at most \(2Q(v)/v\) in negative log probability.
For \(\omega(d)\le T\log T\) the sum of these costs over the positions
for \(d\) is at most \((2+o(1))B_d/d\), by~\eqref{eq:price}.
All other \(d\)'s together cost \(o(1)\) by~\eqref{eq:many}, since
\(h\le J^3\) and there are \(J\) positions. The full cost of the
second exclusions is \(O(JR_*)+o(1)=o(T)\) by~\eqref{eq:lift}.
For the ratio, impose the exclusions through \(Y^{e^{-s}}\) first.
Only the cost for the intervening divisors remains, and
\eqref{eq:massY} bounds it by \(O(Jrs)+o(1)\).
\end{proof}

\section{From residues to actual integers}\label{sec:transfer}

To use Lemma~\ref{lem:model} we need a counting error smaller than
the probability of survival. We also need the estimate on the shorter
progression left after imposing one divisibility condition. The following
form of truncated inclusion--exclusion works for both purposes.
The exclusions include composites, but the progression fixes the
small prime powers. Recording the remaining prime powers through
\(y\) at each position therefore determines every test.

\begin{lemma}\label{lem:transfer}
Let \(Y^{e^{-T/4}}\le y\le Y\) and take any collection of primes
in \((D,y]\). Choose a term uniformly from a progression of \(N\)
consecutive terms whose step is coprime to each of these primes,
where
\[
                         \log N\ge \tfrac12 T^5\log y .
\]
At each prime record which of the first \(J\) arguments it hits, if any,
and the valuation truncated at the largest exponent with
\(\ell^v\le y\). For any event determined by these records, its probability
differs from that in independent uniform residues by \(O(e^{-T^2})\).
\end{lemma}

\begin{proof}
Call a specified prime, position and positive truncated valuation a
category. There are at most \(Jy\) categories, by counting prime powers.
Two different categories at the same prime are mutually exclusive.
For any \(k\) distinct primes, the probability of an intersection of
specified categories differs from the model by at most \(2^k/N\).
Indeed an exact valuation is the difference of two congruence tests,
and a valuation at the truncation point needs only one. Each resulting
simultaneous congruence gives a single class of the term index by the
Chinese remainder theorem.

Let \(U_k\) be the sum of intersection probabilities over unordered
sets of \(k\) categories, with a superscript \({\rm mod}\) for the model.
Independence across primes and Mertens' estimate give
\[
 U_k^{\rm mod}\le\frac1{k!}
         \biggl(\sum_{D<\ell\le y}\frac J\ell\biggr)^k
       \le\frac{(O(JT))^k}{k!}.
\]
The sum of the absolute discrepancies of the individual intersections
is at most \((2Jy)^k/N\).

To pass to an arbitrary event, take \(K=\lceil T^3\rceil\).
Outcomes with at least \(K\) hits cost at most \(U_K\) in the respective
law. For each specified set of fewer than \(K\) hits we also need
\emph{no other hits}. Expand this last requirement by inclusion--exclusion,
stopping at total size \(K-1\). The Bonferroni error is at most the sum
of probabilities of the size-\(K\) intersections extending the specified set.
On summing over all permitted exact sets, each such intersection occurs
at most \(2^K\) times, once for each possible subset. Likewise an
intersection of size \(k<K\) occurs at most \(2^k\) times.
Thus the total error is
\[
      O\biggl(2^K\frac{(O(JT))^K}{K!}
                    +\sum_{k\le K}\frac{(4Jy)^k}{N}\biggr)
                              =O(e^{-T^2}).
\]
For the first term use \(JT=O(T^2)\) and \(K!\ge(K/e)^K\).
For the second, \(\log y\gg\log J\) and \(K=o(T^5)\).
\end{proof}

\subsection{Testing one divisor among the survivors}

From now on probabilities refer to the uniform choice of \(n\) on
one of the two progressions in \((M/3,2M/3]\). Its length in terms is
\(M/(3W)+O(1)\). Lemmas~\ref{lem:model} and~\ref{lem:transfer} give
\begin{equation}\label{eq:survival}
        \Pr(E(Y))=V(Y)+O(e^{-T^2})=(1+o(1))V(Y).
\end{equation}
For \(d<M\) write
\[
      \sigma(d)=-\log\!\left(1-\frac{\log d}{\log M}\right),\qquad
      M_0=M^{1-e^{-T/4}}.
\]
Thus \(\log(M/d)=e^{-\sigma(d)}\log M\). Below \(M_0\) there is
still room to apply the transfer lemma. Above \(M_0\) we will count
directly.

\begin{lemma}\label{lem:one}
For \(j\le H\) and \(d\le M_0\), put \(g=(d,W)\). Then
\begin{equation}\label{eq:one}
     \Pr\big(\mathcal A_j(d)\mid E(Y)\big)
               \ll \frac{g}{d}\,Q(d)\exp\!\big(O(Jr \sigma(d))\big).
\end{equation}
If divisibility is possible then \(g\mid g_j\). For \(j\le J\) it is
also necessary that \(d\) have no prime factor in \((D,Z]\).
\end{lemma}

Each factor in~\eqref{eq:one} has a separate source. The progression
itself gives the factor \(g/d\). Fixing divisibility by \(d\) also fixes
residues at primes that the sieve uses. The factor \(Q(d)\) bounds the
cost of dropping those primes from the tests. The exponential bounds the
cost of lowering the cutoff on the shorter progression.

\begin{proof}
The necessary conditions follow from the progression and the first
exclusions. Suppose the divisibility condition is compatible with the
progression. It retains one term index modulo \(d/g\).
Since \(\log(M/d)\ge e^{T/4}\) and \(\log W\le .01T\), its probability
before the exclusions is at most \(2g/d\), and the remaining progression
has at least \(M/(6Wd)\) terms.

On this progression retain the exclusions only up to
\[
                      y=(M/d)^{1/T^5}=Y^{e^{-\sigma(d)}} .
\]
We have \(\sigma(d)\le T/4\). In addition, delete all hits at the primes in
\(U=\{\ell>D:\ell\mid d\}\) from the tests for \(E(y)\).
Both changes relax the requirements. The new step is
\(\operatorname{lcm}(W,d)\), coprime to every remaining test prime.
The logarithm of the new length is at least
\(\tfrac12\log(M/d)=\tfrac12 T^5\log y\).
Thus Lemma~\ref{lem:transfer} bounds the conditional probability of
surviving, given this divisibility, by the model probability of
\(E(y)^{-U}\) plus \(O(e^{-T^2})\). By~\eqref{eq:remove} this is at most
\[
                        V(y)Q(d)+O(e^{-T^2}).
\]
Multiply by \(2g/d\), divide by~\eqref{eq:survival} and apply
Lemma~\ref{lem:model}. The error is negligible even relative to \(V(Y)\).
\end{proof}

\section{Finishing the comparison}\label{sec:finish}

We show that among the survivors on either progression the mean absolute
error in the prescribed reading tends to zero. In particular each
progression supplies at least one reading with small error.

\subsection{The last divisors and the cost of the lowered cutoff}

Fix any \(j\le H\). For \(M_0<d\le M\), count the multiples of \(d\)
in the entire shifted interval, ignoring even the progression.
There are at most \(M/d+1\le2M/d\). The number of survivors is
\(\gg M V(Y)/W\). Hence the conditional expected number of supported
divisors in this range is at most
\begin{equation}\label{eq:end}
       O\!\left(\frac{W}{V(Y)}\mu_0(M_0,M)\right)
              \ll e^{.012T} r_0 e^{-T/4}=o(1).
\end{equation}
Here we used~\eqref{eq:massM} with \(s=T/4\) and
\(R_0\le e^{J/5}\), \(J\le10^{-6}T\).

For \(d\le M_0\), use Lemma~\ref{lem:one}. The total contribution from
\(\omega(d)>T\log T\) is \(o(1)\), uniformly in \(j\), by~\eqref{eq:many}.
Indeed \(g\le g_j\ll_t(H+1)^{5/2}\) for possible divisors, and the
exponential in~\eqref{eq:one} is at most \(\exp(o(T))\) since \(Jr=o(1)\).
It remains to sum that exponential against \(1/d\) for the other divisors.
Here the joint choice of \(M\) and \(Y\) pays off. Each unit increase in
\(\sigma(d)\) reduces our upper bound on the available mass by a factor
\(e\), while the cost of lowering the cutoff grows by a factor of only
\(\exp(O(Jr))=1+o(1)\).

For any fixed \(C_1>0\),
\begin{align}
 \sum_{\substack{d\in\loc\\Y<d\le M_0}}
       \frac{\exp(C_1Jr \sigma(d))}{d} &=o(1),\label{eq:earlysum}\\
 \sum_{\substack{d\in S\\d\le M_0}}
       \frac{\exp(C_1Jr \sigma(d))}{d} &\ll R_0+1.\label{eq:latesum}
\end{align}
For \(\sigma(d)<1\) the exponential is bounded. In~\eqref{eq:earlysum}
we then pay \(O(r\log T)=o(1)\) by~\eqref{eq:massMY} and
\(J\ge10\log T\). In~\eqref{eq:latesum} we pay \(O(R_0)\).
For \(k\le \sigma(d)<k+1\), \(k\ge1\), we have \(d\ge M^{1-e^{-k}}\).
By~\eqref{eq:massM}, letting \(s\) increase to \(k\) from below to include the endpoint, the corresponding contributions are
\[
        \ll r e^{-k+C_1Jr(k+1)}
             \quad\text{and}\quad
        \ll r_0 e^{-k+C_1Jr(k+1)}
\]
respectively. The geometric series are \(O(r)\) and \(O(r_0)\), since
\(Jr\to0\). This is the compensation described in
Section~\ref{sec:strategy}. The loss in both sums involves the smaller
quantity \(r\), since only divisors from \(\loc\) were being excluded.

\subsection{The three ranges of positions}

\emph{The first \(J\) positions.}
Under \(E(Y)\), all supported divisors at position \(j\le J\) other
than the divisors of \(g_j\) lie in \(\loc\) and exceed \(Y\).
For them we may use the second bound of~\eqref{eq:price} after discarding
the negligible contribution of many prime factors. Combining
\eqref{eq:growth}, \eqref{eq:one}, \eqref{eq:end} and~\eqref{eq:earlysum},
the expected number of extra supported divisors is at most
\(o(1)(j+1)^{5/2}\) uniformly. Each contributes at most \(C\) in absolute
value. Thus
\begin{equation}\label{eq:early}
 \E\biggl[\sum_{j=1}^J b^{-j}|F(n+s_j)-F(g_j)|\,\biggm|\,E(Y)\biggr]=o(1).
\end{equation}

\emph{Positions \(J<j\le H\).}
We now allow every supported divisor and pay the first bound
\(e^{J/5}\) in~\eqref{eq:price}. By~\eqref{eq:latesum} and the same
estimates the expected weighted absolute contribution is
\[
       \ll (1+R_0)e^{J/5}\sum_{j>J}b^{-j}(j+1)^{5/2}=o(1).
\]
Indeed \(R_0\le e^{J/5}\) and \(2/5<\log 2\), so the geometric decay suffices even at base two.

\emph{Positions beyond \(H\).}
For \(H<j\le M\) average over all integers through \(2M\) before
dividing by the number of survivors. The elementary count
\(\sum_{k\le z}\tau(k)\le z(1+\log z)\) gives the bound
\[
                 \ll \frac W{V(Y)}\,b^{-H}\log M
                         \ll e^{.012T} b^{-T^2} e^T=o(1).
\]
For \(j>M\) use \(|F(n+s_j)|\le C(M+j)\) pointwise.

Each progression supplies an integer \(U(n)\) within \(o(1)\) of
\(q\sum_{j\le J}b^{-j}F(g_j)\). By~\eqref{eq:growth}, subtracting the
two integers contradicts~\eqref{eq:separation}. This proves
Theorem~\ref{thm:loc} and hence Theorem~\ref{thm:mass}.
\hfill\(\square\)

\subsection{The logarithm in the denominator}

Suppressing a tail of size \(T\) takes about \(\log T\) positions.
Each supported divisor has \(J\) chances to occur. The resulting factor
\(J\) in~\eqref{eq:lift} enters the exponent in~\eqref{eq:ratios}, so we
need \(Jr=o(1)\), or \(R_*=o(T/J)\). Can one remove the factor
\(\log T\) in Theorem~\ref{thm:mass}?

\section*{Verification}

In the extracted \texttt{reciprocal-mass-checks.zip}, run
\texttt{python3 checks/check.py}. It tests the example in
Section~\ref{sec:examples}, 531,939 prime-power comparisons, 2,400 lift
averages, 49,152 exclusion families, 54 inclusion--exclusion truncations
and 15,552 regroupings in~\eqref{eq:dilation}.

Another AI model independently reviewed the mathematics and exposition
of the 15 and 16 December 2026 drafts. It proposed \(A_0\) in
Section~\ref{sec:examples}, reproduced the numerical checks and found no proof gap.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{1.5pt}
\setlength{\parsep}{0pt}
\bibitem{Bloom} T.~F. Bloom,
\href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem \#257},
\emph{Erd\H{o}s Problems}.
\bibitem{Cook} W.~Cook,
\href{https://wcook04.github.io/practical-formal-verification/papers/erdos-257-mersenne-support-subseries.pdf}{Irrationality criteria for Lambert subseries},
preprint, 30 September 2026.
\bibitem{Companion} W.~Cook,
\href{https://wcook04.github.io/practical-formal-verification/papers/erdos257-mersenne-reasoning-surface.pdf}{Reciprocal Mersenne subseries. Support criteria, finite arithmetic and conditional orbit problems},
preprint, 30 September 2026.
\bibitem{E48} P.~Erd\H{o}s,
\href{https://www.renyi.hu/~p_erdos/1948-04.pdf}{On arithmetical properties of Lambert series},
\emph{J. Indian Math. Soc.} \textbf{12} (1948), 63--66.
\bibitem{E68} P.~Erd\H{o}s,
\href{https://www.renyi.hu/~p_erdos/1969-09.pdf}{On the irrationality of certain series},
\emph{Math. Student} \textbf{36} (1968), 222--226, issued 1969.
\bibitem{E88} P.~Erd\H{o}s,
\href{https://doi.org/10.1017/CBO9780511897184.009}{On the irrationality of certain series: problems and results},
in \emph{New Advances in Transcendence Theory}, Cambridge University Press,
1988, 102--109.
\bibitem{Mertens} F.~Mertens,
\href{https://doi.org/10.1515/crll.1874.78.46}{Ein Beitrag zur analytischen Zahlentheorie},
\emph{J. Reine Angew. Math.} \textbf{78} (1874), 46--62.
\href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN243919689_0078/LOG_0005.pdf\#page=8}{G\"ottingen scan}.
\bibitem{Ringer} S.~Ringer,
\href{https://hexagonmath.org/2612.01141v1}{The Erd\H{o}s--Borwein constant and the digits of Lambert series},
Hexagon 2612.01141v1 (2026).
\bibitem{TT} T.~Tao and J.~Ter\"av\"ainen,
\href{https://arxiv.org/abs/2512.01739v2}{Quantitative correlations and some problems on prime factors of consecutive integers},
arXiv:2512.01739v2.
\bibitem{Sparse} twinheterodox,
\href{https://hexagonmath.org/2611.01392v1}{Rational relations among sparse Lambert sums},
Hexagon 2611.01392v1 (2026).
\bibitem{Prime} twinheterodox,
\href{https://hexagonmath.org/2611.01468v1}{Prime Lambert sums at powers of one base},
Hexagon 2611.01468v1 (2026).
\bibitem{Three} twinheterodox,
\href{https://hexagonmath.org/2612.01341v1}{Every infinite Lambert subseries with at most three prime factors per exponent is irrational},
Hexagon 2612.01341v1 (2026).
\bibitem{Villarino} M.~B. Villarino,
\href{https://arxiv.org/abs/math/0504289v3}{Mertens' proof of Mertens' theorem},
arXiv:math/0504289v3 (2005).
\end{thebibliography}
\end{document}